\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\title{Constructive Chinese Remainder Bijection, Exact Uniqueness, and Totient Multiplicativity}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external imports) of the Chinese Remainder Theorem (CRT) and its classical arithmetic consequences. Starting from an executable extended Euclidean algorithm proving B\'ezout's identity $ax + by = \gcd(a,b)$ over $\mathbb{Z}$, we establish: (1)~a constructive two-modulus CRT solution $\mathrm{crt}_2(m, n, a, b) \in [0, mn)$ inducing an explicit ring isomorphism $\mathrm{Fin}(mn) \simeq \mathrm{Fin}\,m \times \mathrm{Fin}\,n$ preserving $0$, $1$, addition, and multiplication, with exact uniqueness modulo $mn$; (2)~a generalized recursive multi-modulus CRT algorithm $\mathrm{crtList}$ for any list of pairwise coprime positive moduli $[m_1, \dots, m_k]$ and residues $[a_1, \dots, a_k]$, proving $\mathrm{crtList} < \prod m_i$, simultaneous congruence satisfaction, and exact uniqueness modulo $\prod m_i$; (3)~the exact unit-group characterization $\gcd(x, mn) = 1 \iff \gcd(x \bmod m, m) = 1 \land \gcd(x \bmod n, n) = 1$ and the induced constructive bijection on units; (4)~the exact multiplicativity of Euler's totient function $\varphi(mn) = \varphi(m)\varphi(n)$ for coprime $m, n$, proved via elementary finite double counting over the CRT bijection; and (5)~Gauss's totient divisor sum identity $\sum_{d \mid n} \varphi(d) = n$ for all $n \ge 1$, proved via the same double-counting framework. Every theorem is verified with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}

The Chinese Remainder Theorem (CRT) originates in the classic problem of Sunzi (\emph{Sunzi Suanjing}, c.~4th century CE)~\cite{sunzi}, which asks for the smallest positive integer leaving remainders $2, 3, 2$ upon division by $3, 5, 7$, respectively. Its modern algebraic and number-theoretic formulation---together with the systematic theory of congruences, the totient function $\varphi(n)$, and the divisor sum identity $\sum_{d \mid n} \varphi(d) = n$---was developed by Gauss in his \emph{Disquisitiones Arithmeticae}~\cite{gauss1801}; see Hardy and Wright~\cite{hardywright1979} for a standard exposition.

In this paper we give a fully constructive, zero-dependency formalization of this classical cluster of results in Lean~4.37.1 (\texttt{HexagonPapers.Paper28}). Rather than relying on abstract quotient-ring machinery or external finite-set libraries such as Mathlib's \texttt{Finset}, we build every component directly on \texttt{Nat}, \texttt{Int}, \texttt{Fin}, and \texttt{List}:
\begin{enumerate}
  \item An executable extended Euclidean algorithm \texttt{extGcd} with a complete B\'ezout proof and derived coprimality lemmas.
  \item An explicit two-modulus CRT reconstruction \texttt{crt2} yielding a bundled ring isomorphism \texttt{RingEquivCRT} between $\mathbb{Z}/(mn)\mathbb{Z}$ and $(\mathbb{Z}/m\mathbb{Z}) \times (\mathbb{Z}/n\mathbb{Z})$.
  \item A generalized recursive multi-modulus solver \texttt{crtList} with exact bounds, congruence verification, and uniqueness modulo $\prod_i m_i$.
  \item An explicit unit-group bijection \texttt{crt\_units\_bij} and \texttt{crtUnitsFwd}/\texttt{crtUnitsInv} between $(\mathbb{Z}/(mn)\mathbb{Z})^\times$ and $(\mathbb{Z}/m\mathbb{Z})^\times \times (\mathbb{Z}/n\mathbb{Z})^\times$.
  \item A concise double-counting toolkit (\texttt{sumRange}) yielding self-contained proofs of both $\varphi(mn) = \varphi(m)\varphi(n)$ and $\sum_{d \mid n} \varphi(d) = n$.
\end{enumerate}

The standalone Lean 4 package is included in \texttt{anc/} and compiles cleanly via \texttt{lake build}.

\section{Extended Euclidean Algorithm and B\'ezout Identity}

Define $\mathrm{extGcd} : \mathbb{N} \times \mathbb{N} \to \mathbb{Z} \times \mathbb{Z}$ by well-founded recursion on the first argument:
\[
\mathrm{extGcd}(0, b) = (0, 1), \qquad
\mathrm{extGcd}(a + 1, b) = \bigl(y - \lfloor b / (a + 1) \rfloor x,\; x\bigr),
\]
where $(x, y) = \mathrm{extGcd}(b \bmod (a + 1),\; a + 1)$.

\begin{theorem}[B\'ezout Identity]
\label{thm:bezout}
For all $a, b \in \mathbb{N}$,
\[
a \cdot (\mathrm{extGcd}(a, b))_1 + b \cdot (\mathrm{extGcd}(a, b))_2 = \gcd(a, b)
\]
in $\mathbb{Z}$ (\texttt{extGcd\_spec}). In particular, if $\gcd(m, n) = 1$, then $m x + n y = 1$ for $(x, y) = \mathrm{extGcd}(m, n)$ (\texttt{bezout\_coprime}).
\end{theorem}

\begin{proof}
By well-founded induction matching the recursion of $\mathrm{extGcd}$. When $a = 0$, $0 \cdot 0 + b \cdot 1 = b = \gcd(0, b)$. For $a + 1$, writing $b = \lfloor b/(a+1) \rfloor (a+1) + (b \bmod (a+1))$ and applying the inductive hypothesis together with $\gcd(a+1, b) = \gcd(b \bmod (a+1), a+1)$ gives the identity.
\end{proof}

From Theorem~\ref{thm:bezout} we derive Euclid's lemma (\texttt{dvd\_of\_coprime\_dvd\_mul\_left}, \texttt{dvd\_of\_coprime\_dvd\_mul\_right}), common-multiple divisibility for coprime moduli (\texttt{mul\_dvd\_of\_coprime}: if $\gcd(m,n) = 1$, $m \mid x$, and $n \mid x$, then $mn \mid x$), and the equivalence
\[
\gcd(x, mn) = 1 \iff \gcd(x, m) = 1 \land \gcd(x, n) = 1
\]
(\texttt{coprime\_mul\_right\_iff}).

\section{Constructive Two-Modulus CRT and Ring Isomorphism}

For $z \in \mathbb{Z}$ and $M > 0$, define the canonical nonnegative residue $\mathrm{intModNat}(z, M) = (z \bmod M).\mathrm{toNat} \in [0, M)$. For coprime $m, n \ge 1$, let $(p_1, p_2) = \mathrm{extGcd}(m, n)$ so that $m p_1 + n p_2 = 1$, and define
\[
\mathrm{crt}_2(m, n, a, b) = \mathrm{intModNat}\bigl(a n p_2 + b m p_1,\; mn\bigr).
\]

\begin{theorem}[Two-Modulus CRT and Exact Uniqueness]
\label{thm:crt2}
Let $m, n \ge 1$ with $\gcd(m, n) = 1$.
\begin{enumerate}
  \item For all $a, b \in \mathbb{N}$, $\mathrm{crt}_2(m, n, a, b) < mn$ (\texttt{crt2\_lt}), $\mathrm{crt}_2(m, n, a, b) \equiv a \pmod m$ (\texttt{crt2\_mod\_left}), and $\mathrm{crt}_2(m, n, a, b) \equiv b \pmod n$ (\texttt{crt2\_mod\_right}).
  \item For all $x, y \in \mathbb{N}$, if $x \equiv y \pmod m$ and $x \equiv y \pmod n$, then $x \equiv y \pmod{mn}$ (\texttt{crt2\_unique\_mod}). If additionally $x, y < mn$, then $x = y$ (\texttt{crt2\_unique}).
\end{enumerate}
\end{theorem}

\begin{proof}
Since $n p_2 = 1 - m p_1$, we have
\[
a n p_2 + b m p_1 = a + m(b p_1 - a p_1) \equiv a \pmod m.
\]
Since $m \mid mn$, reducing modulo $mn$ and then modulo $m$ preserves the residue modulo $m$. The proof modulo $n$ is symmetric. For uniqueness, $m \mid |x - y|$ and $n \mid |x - y|$ imply $mn \mid |x - y|$ by \texttt{mul\_dvd\_of\_coprime}, hence $x \equiv y \pmod{mn}$.
\end{proof}

Define the forward map $\Phi : \mathrm{Fin}(mn) \to \mathrm{Fin}\,m \times \mathrm{Fin}\,n$ by $\Phi(x) = (x \bmod m,\; x \bmod n)$ (\texttt{crt2Fwd}) and the inverse map $\Psi(a, b) = \mathrm{crt}_2(m, n, a, b)$ (\texttt{crt2Inv}).

\begin{theorem}[CRT Ring Isomorphism]
\label{thm:ring-iso}
For $m, n \ge 1$ with $\gcd(m, n) = 1$, the pair $(\Phi, \Psi)$ forms a constructive ring isomorphism (\texttt{crt2Equiv}):
\begin{enumerate}
  \item $\Psi(\Phi(x)) = x$ and $\Phi(\Psi(p)) = p$ (\texttt{crt2\_left\_inv}, \texttt{crt2\_right\_inv}).
  \item $\Phi(0) = (0, 0)$ and $\Phi(1 \bmod mn) = (1 \bmod m,\; 1 \bmod n)$.
  \item $\Phi\bigl((x + y) \bmod mn\bigr) = \bigl((x_1 + y_1) \bmod m,\; (x_2 + y_2) \bmod n\bigr)$ and $\Phi\bigl((xy) \bmod mn\bigr) = \bigl((x_1 y_1) \bmod m,\; (x_2 y_2) \bmod n\bigr)$, where $\Phi(x) = (x_1, x_2)$ and $\Phi(y) = (y_1, y_2)$.
\end{enumerate}
Moreover, the inverse map directly preserves zero, one, addition, and multiplication modulo $mn$ (\texttt{crt2\_zero}, \texttt{crt2\_one}, \texttt{crt2\_add}, \texttt{crt2\_mul}).
\end{theorem}

\section{Generalized Multi-Modulus CRT}

For a list of moduli $M = [m_1, \dots, m_k]$, let $\mathrm{prodList}(M) = \prod_{i=1}^k m_i$, and assume every $m_i > 0$ (\texttt{allPos}) and $\gcd(m_i, m_j) = 1$ for all $i \ne j$ (\texttt{pairwiseCoprime}). Define $\mathrm{crtList}$ recursively by
\[
\mathrm{crtList}([\,], \_) = 0, \qquad
\mathrm{crtList}(m :: ms,\; a :: as) = \mathrm{crt}_2\bigl(m,\; \mathrm{prodList}(ms),\; a,\; \mathrm{crtList}(ms, as)\bigr).
\]

\begin{theorem}[Generalized Multi-Modulus CRT]
\label{thm:crt-list}
Let $M = [m_1, \dots, m_k]$ and $A = [a_1, \dots, a_k]$ be lists of equal length with all $m_i > 0$ and pairwise coprime. Then $x = \mathrm{crtList}(M, A)$ satisfies:
\begin{enumerate}
  \item $x < \prod_{i=1}^k m_i$ (\texttt{crtList\_lt});
  \item $x \equiv a_i \pmod{m_i}$ for every $1 \le i \le k$ (\texttt{crtList\_correct});
  \item for any $y \in \mathbb{N}$ with $y \equiv a_i \pmod{m_i}$ for all $i$, we have $y \equiv x \pmod{\prod_{i=1}^k m_i}$ (\texttt{crtList\_unique\_mod}), and if $y < \prod_{i=1}^k m_i$ then $y = x$ (\texttt{crtList\_unique}).
\end{enumerate}
The combined existence and uniqueness statement is formalized as \texttt{crtList\_exists\_unique}.
\end{theorem}

\begin{proof}
By induction on $M$. In the cons step $m :: ms$, pairwise coprimality implies $\gcd(m, \mathrm{prodList}(ms)) = 1$ (\texttt{coprime\_prodList}), and every modulus $m_j \in ms$ divides $\mathrm{prodList}(ms)$ (\texttt{mem\_dvd\_prodList}). Theorem~\ref{thm:crt2} yields both the congruence modulo $m$ and the congruence modulo $\mathrm{prodList}(ms)$, which projects to all moduli in $ms$. Uniqueness follows symmetrically by induction and \texttt{crt2\_unique\_mod}.
\end{proof}

\section{Unit-Group Bijection, Totient Multiplicativity, and Gauss's Identity}

Define Euler's totient function constructively by
\[
\varphi(n) = \sum_{k=0}^{n-1} \mathbf{1}[\gcd(k, n) = 1]
\]
(\texttt{totient}), using the elementary finite-sum operator $\mathrm{sumRange}(f, n) = \sum_{k=0}^{n-1} f(k)$.

\begin{theorem}[Exact Unit-Group Bijection]
\label{thm:units}
For all $m, n, x \in \mathbb{N}$,
\[
\gcd(x, mn) = 1 \iff \gcd(x \bmod m, m) = 1 \land \gcd(x \bmod n, n) = 1
\]
(\texttt{crt\_units\_bij}). When $m, n \ge 1$ and $\gcd(m, n) = 1$, this restricts \texttt{crt2Equiv} to a constructive bijection between $\mathrm{UnitsMod}(mn)$ and $\mathrm{UnitsMod}(m) \times \mathrm{UnitsMod}(n)$ (\texttt{crtUnits\_left\_inv}, \texttt{crtUnits\_right\_inv}).
\end{theorem}

To deduce cardinality identities without external permutation or finite-set libraries, we prove three elementary double-counting lemmas for \texttt{sumRange}:
\begin{itemize}
  \item order exchange (\texttt{sumRange\_swap}): $\sum_{i=0}^{M-1} \sum_{j=0}^{N-1} f(i, j) = \sum_{j=0}^{N-1} \sum_{i=0}^{M-1} f(i, j)$;
  \item Kronecker delta evaluation (\texttt{sumRange\_eq\_indicator}, \texttt{sumRange\_weighted\_eq}): for $k < N$, $\sum_{x=0}^{N-1} \mathbf{1}[x = k] \cdot c = c$;
  \item pair selection (\texttt{sumRange\_pair\_indicator}): for $m, n > 0$, $\sum_{a=0}^{m-1} \sum_{b=0}^{n-1} \mathbf{1}[x \bmod m = a \land x \bmod n = b] g(a, b) = g(x \bmod m, x \bmod n)$.
\end{itemize}

\begin{theorem}[Multiplicativity of Euler's Totient]
\label{thm:totient-mul}
For all $m, n \in \mathbb{N}$ with $\gcd(m, n) = 1$,
\[
\varphi(mn) = \varphi(m)\,\varphi(n)
\]
(\texttt{totient\_mul\_coprime}).
\end{theorem}

\begin{proof}
If $m = 0$ or $n = 0$, both sides equal $0$. For $m, n > 0$, let $I(a, b) = \mathbf{1}[\gcd(a, m) = 1 \land \gcd(b, n) = 1]$. By Theorem~\ref{thm:units}, pair selection, and swapping sums,
\begin{align*}
\varphi(mn)
  &= \sum_{x=0}^{mn-1} I(x \bmod m, x \bmod n) \\
  &= \sum_{a=0}^{m-1} \sum_{b=0}^{n-1} \sum_{x=0}^{mn-1} \mathbf{1}[x \bmod m = a \land x \bmod n = b]\, I(a, b).
\end{align*}
By \texttt{crt2\_eq\_iff}, for each $(a, b) \in [0, m) \times [0, n)$ the condition $(x \bmod m = a \land x \bmod n = b)$ holds for the unique $x = \mathrm{crt}_2(m, n, a, b) < mn$. Evaluating the inner delta sum gives $\sum_{a=0}^{m-1} \sum_{b=0}^{n-1} I(a, b) = \varphi(m)\varphi(n)$.
\end{proof}

\begin{theorem}[Gauss's Totient Divisor Sum Identity]
\label{thm:gauss}
For every integer $n \ge 1$,
\[
\sum_{\substack{1 \le d \le n \\ d \mid n}} \varphi(d) = n
\]
(\texttt{sum\_totient\_divisors}).
\end{theorem}

\begin{proof}
For each $k \in [0, n)$, let $g = \gcd(k, n)$, $d_0 = n / g$, and $j_0 = k / g$. Then $0 < d_0 \le n$, $d_0 \mid n$, $0 \le j_0 < d_0$, and $\gcd(j_0, d_0) = 1$. Conversely, for any positive divisor $d \mid n$ and $j < d$ with $\gcd(j, d) = 1$, the integer $k = (n/d) j$ satisfies $k < n$ and $\gcd(k, n) = n/d$, hence $(d, j) = (n / \gcd(k, n),\; k / \gcd(k, n))$ (\texttt{divisor\_totient\_repr\_iff}). Writing $P(k, d, j) = \mathbf{1}[d > 0 \land d \mid n \land \gcd(j, d) = 1 \land k = (n/d)j]$ and exchanging the order of summation gives
\[
\sum_{\substack{1 \le d \le n \\ d \mid n}} \varphi(d)
  = \sum_{d=0}^{n} \sum_{j=0}^{d-1} \sum_{k=0}^{n-1} P(k, d, j)
  = \sum_{k=0}^{n-1} \sum_{d=0}^{n} \sum_{j=0}^{d-1} P(k, d, j)
  = \sum_{k=0}^{n-1} 1 = n. \qedhere
\]
\end{proof}

\section{Worked Examples}

All examples below are evaluated directly by the Lean~4 kernel via \texttt{\#eval} in \texttt{Paper28.lean} (without \texttt{native\_decide}).

\begin{example}[Sunzi's Classic Problem]
For $M = [3, 5, 7]$ and $A = [2, 3, 2]$, $\mathrm{crtList}([3, 5, 7], [2, 3, 2]) = 23$, and $(23 \bmod 3, 23 \bmod 5, 23 \bmod 7) = (2, 3, 2)$ with $\prod M = 105$.
\end{example}

\begin{example}[Two-Modulus CRT and B\'ezout Identity]
For $m = 7, n = 11$, $\mathrm{extGcd}(7, 11) = (-3, 2)$ satisfies $7(-3) + 11(2) = 1$. For residues $(a, b) = (3, 5)$, $\mathrm{crt}_2(7, 11, 3, 5) = 38$, and $(38 \bmod 7, 38 \bmod 11) = (3, 5)$.
\end{example}

\begin{example}[Ring Homomorphism on $m = 5, n = 7$]
For $mn = 35$:
\[
\mathrm{crt}_2(5, 7, 2 + 4, 3 + 5) = 1 = (\mathrm{crt}_2(5, 7, 2, 3) + \mathrm{crt}_2(5, 7, 4, 5)) \bmod 35,
\]
\[
\mathrm{crt}_2(5, 7, 2 \cdot 4, 3 \cdot 5) = 8 = (\mathrm{crt}_2(5, 7, 2, 3) \cdot \mathrm{crt}_2(5, 7, 4, 5)) \bmod 35.
\]
\end{example}

\begin{example}[Totient Multiplicativity and Gauss's Identity]
Table~\ref{tab:examples} summarizes the kernel-evaluated checks for $\varphi(mn) = \varphi(m)\varphi(n)$ and $\sum_{d \mid n} \varphi(d) = n$.
\end{example}

\begin{table}[h]
\centering
\caption{Kernel-checked evaluations of totient multiplicativity and Gauss's divisor sum.}
\label{tab:examples}
\begin{tabular}{@{}lccl@{}}
\toprule
Identity & Parameters & Left-hand side & Right-hand side \\
\midrule
$\varphi(mn) = \varphi(m)\varphi(n)$ & $(m, n) = (3, 5)$ & $8$ & $8$ \\
$\varphi(mn) = \varphi(m)\varphi(n)$ & $(m, n) = (7, 11)$ & $60$ & $60$ \\
$\varphi(mn) = \varphi(m)\varphi(n)$ & $(m, n) = (4, 3)$ & $4$ & $4$ \\
$\varphi(3 \cdot 5 \cdot 7) = \varphi(3)\varphi(5)\varphi(7)$ & $105$ & $48$ & $48$ \\
$\sum_{d \mid n} \varphi(d) = n$ & $n \in \{6, 12, 18, 24, 30, 105\}$ & \multicolumn{2}{c}{$(6,6), (12,12), (18,18), (24,24), (30,30), (105,105)$} \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification Summary}

All definitions and proofs reside in the single self-contained file \texttt{HexagonPapers/Paper28.lean} (also packaged in \texttt{anc/Paper28.lean} with \texttt{lakefile.toml}, \texttt{lean-toolchain}, and \texttt{LICENSE}). Compiling with Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}) produces zero errors and zero warnings. A textual audit confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom \texttt{axiom} declarations. Table~\ref{tab:verification} lists the main verified declarations and their axiom dependencies reported by \texttt{\#print axioms}.

\begin{table}[h]
\centering
\caption{Summary of formally verified theorems in \texttt{HexagonPapers.Paper28}. All declarations depend only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.}
\label{tab:verification}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.71\textwidth}@{}}
\toprule
Section & Verified Lean Declarations \\
\midrule
B\'ezout & \texttt{extGcd\_spec}, \texttt{bezout\_coprime} \\
Two-modulus CRT & \texttt{crt2\_lt}, \texttt{crt2\_mod\_left}, \texttt{crt2\_mod\_right} \\
CRT uniqueness & \texttt{crt2\_unique\_mod}, \texttt{crt2\_unique} \\
Bijection & \texttt{crt2\_left\_inv}, \texttt{crt2\_right\_inv} \\
Ring morphism & \texttt{crt2\_zero}, \texttt{crt2\_one}, \texttt{crt2\_add}, \texttt{crt2\_mul}, \texttt{crt2Equiv} \\
Multi-modulus CRT & \texttt{crtList\_lt}, \texttt{crtList\_correct} \\
Multi-modulus uniq. & \texttt{crtList\_unique\_mod}, \texttt{crtList\_unique}, \texttt{crtList\_exists\_unique} \\
Unit-group bijection & \texttt{crt\_units\_bij}, \texttt{crt2\_coprime\_iff}, \texttt{crtUnits\_left\_inv}, \texttt{crtUnits\_right\_inv} \\
Totient mult. & \texttt{totient\_mul\_coprime} \\
Gauss divisor sum & \texttt{sum\_totient\_divisors} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}